\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Optimal matrix-vector queries for Gram completion with a rank bound}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\title[Optimal matrix-vector queries for Gram completion]{Optimal matrix-vector queries for Gram completion with a rank bound}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\hypersetup{pdfkeywords={Gram matrix completion, matrix-vector products, generalized Nystrom method, minimax error, randomized algorithms}}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
We determine the deterministic minimax error in every unitarily
invariant norm for a missing Gram block queried from either side.
A rank bound truncates the singular value list in the formula.
With private randomness the least number of products for perfect
recovery is the minimum of twice the rank bound and the two known
support dimensions. Below this budget every adaptive algorithm has
success probability zero on some input. We obtain the corresponding
threshold for unequal costs, and a sharp expected norm bound when
the larger diagonal block is the identity.
\end{abstract}
\maketitle

\section{The optimal split}

Suppose that $A$ and $B$ are known positive semidefinite matrices of
sizes $n$ and $m$, respectively. Write
$\alpha_i=\sqrt{\lambda_i(A)}$, $\beta_i=\sqrt{\lambda_i(B)}$ in
decreasing order, padding by zeros. We are given access to $X$ with
\begin{equation}\label{block}
 \begin{pmatrix}A&X\\X^*&B\end{pmatrix}\succeq0.
\end{equation}
A left query chooses $u$ and returns $X^*u$. A right query chooses
$v$ and returns $Xv$. The directions and sides may depend on previous
answers. We first study deterministic strategies.

One example is the cross-kernel between two feature collections
each with its own known Gram matrix. Another is a pair of families
with separately tabulated heights. The polarization identity
in \cite[\S3.2]{guide} makes the missing pairings a block as in
\eqref{block}. We study the information furnished by positivity
alone. Active entry sampling under low rank assumptions was studied
in \cite{bgn}. Here a single operation reveals pairings against one
linear combination across an entire family.

Fix a unitarily invariant norm $\|\cdot\|_\Phi$, with symmetric gauge
$\Phi$ on the $h=\min(n,m)$ singular values. For instance, the operator
and Frobenius norms use $\ell^\infty$ and $\ell^2$.
\begin{theorem}\label{split}
If left and right queries cost $c_L,c_R>0$, respectively, the
minimum worst-case error $\|X-\widehat X\|_\Phi$ with budget $T$ is
\begin{equation}\label{value}
 \min_{\substack{0\le p\le n,\ 0\le q\le m\\c_Lp+c_Rq\le T}}
 \Phi\big((\alpha_{p+i}\beta_{q+i})_{i=1}^h\big),
\end{equation}
where $p,q$ are integers. For a minimizing pair it suffices to query
the first $p$ eigenvectors of $A$ and the first $q$ eigenvectors of
$B$. In their joint row and column coordinates set the unobserved
rectangle to zero. A positive semidefinite completion with the same
guarantee is given in Theorem \ref{posterior}.
\end{theorem}

\section{A product radius}

For a matrix $D$ let $s_i(D)$ denote its singular values padded by
zeros. A contraction has operator norm at most one.
\begin{lemma}\label{radius}
For compatible matrices $D,E$ with product through an arbitrary
rectangular contraction $C$, the maximum of $\|DCE\|_\Phi$ is
\[
 \Phi\big((s_i(D)s_i(E))_{i=1}^h\big).
\]
\end{lemma}
\begin{proof}
The trace variational formula for a sum of $j$ singular values
maximizes $|\operatorname{tr}(U^*DCEV)|$ over $j$-column isometries
$U,V$. By the singular value trace inequality this is bounded by
$\sum_{i=1}^j s_i(U^*D)s_i(CEV)\le\sum_{i=1}^j s_i(D)s_i(E)$.
Dominance of partial sums implies the norm bound \cite{bhatia}.
Take $C$ to map the left singular vectors of $E$ to the right
singular vectors of $D$ in order, setting unused directions to zero.
\end{proof}

\begin{proof}[Proof of Theorem \ref{split}]
Condition \eqref{block} is equivalent to
$X=A^{1/2}CB^{1/2}$ with $C$ a contraction. Indeed positivity gives
$|u^*Xv|^2\le(u^*Au)(v^*Bv)$, defining a bounded form on the two
square-root ranges. Extending its representing contraction by zero
suffices. Conversely this inequality implies block positivity.

Let $P,Q$ project onto the leading $p,q$ eigenvectors. The queries
give $PX$ and $XQ$. The error of $PX+XQ-PXQ$ is
$(I-P)X(I-Q)$, bounded by \eqref{value} for the selected split by
Lemma \ref{radius}.

For the converse follow the strategy on the zero transcript. Suppose
it makes $p$ left and $q$ right queries. Cap the counts at $n,m$,
respectively, since these bound the span dimensions and capping
preserves affordability. Now let $P,Q$ project onto
the spans of the queried $A^{1/2}u$ and $B^{1/2}v$, respectively.
Every matrix
\[
 X=A^{1/2}(I-P)C(I-Q)B^{1/2}
\]
with $C$ a contraction produces that same transcript, as does $-X$.
At least one of the two errors is at least $\|X\|_\Phi$. By singular
value interlacing for a rank $p$ perturbation,
$s_i(A^{1/2}(I-P))\ge\alpha_{p+i}$, and likewise on the right.
Lemma \ref{radius} proves the lower bound, even though the split may
depend on the answers.
\end{proof}

\section{Error after observations}

View the two families as columns of $F,G$ with $F^*F=A$,
$G^*G=B$, $F^*G=X$. Stack the queried vectors $Fu,Gv$ as columns
of $H$. The transcript determines the three matrices
$K=H^*H$, $L=F^*H$, $R=G^*H$. One may include in $H$ any initial
anchors with the same known pairings, provided their Gram data are
part of the model. Write $K^\dagger$ for the Moore--Penrose inverse.
Set
\[
 X_0=LK^\dagger R^*,\quad
 A_0=A-LK^\dagger L^*,\quad
 B_0=B-RK^\dagger R^* .
\]
\begin{theorem}\label{posterior}
For a feasible transcript the set of compatible blocks is
\[
 X_0+A_0^{1/2} C B_0^{1/2},\qquad \|C\|_{\rm op}\le1.
\]
The feasible minimax estimate $X_0$ has error radius
$\Phi((\sqrt{\lambda_i(A_0)\lambda_i(B_0)})_{i=1}^h)$.
\end{theorem}
\begin{proof}
Project onto the span of $H$ by $HK^\dagger H^*$. The projected
families have cross block $X_0$, and the residual families have Gram
matrices $A_0,B_0$. Conversely choose any admissible residual cross
block by \eqref{block} and realize both residual families in a space
orthogonal to the anchors. For every queried $Fu$, $u^*A_0u=0$,
so that the corresponding combination has zero residual and agrees
with its prescribed anchor. The same holds on the right. The original
transcript is therefore preserved. Central symmetry and Lemma
\ref{radius} give the radius.
\end{proof}

In particular the optimal design with initial anchors follows from
\eqref{value} on the two residual matrices. The conditional center
can only improve the worst-case error of any other estimator for
those observations.

\begin{example}
Let $A=B=\operatorname{diag}(100,1,1)$ and allow two unit-cost
queries. Spending both on either side gives optimal operator error
$10$. Splitting them gives error $1$, and Frobenius error $\sqrt2$
instead of $10$. When the leading cross entry has modulus $100$,
the corresponding feature vectors are collinear. In this case the
second leading-direction query is redundant and one can spend it on
another direction, as the residual formula detects.
\end{example}

\section{A rank bound and private randomness}

Now assume $\operatorname{rank} X\le r$, with
$1\le r\le\min(n_0,m_0)$, where $n_0=\operatorname{rank} A$ and
$m_0=\operatorname{rank} B$. Estimates may be arbitrary matrices.

\begin{theorem}\label{truncated}
For deterministic queries the minimum worst-case error is
\eqref{value} with all entries of index $i>r$ replaced by zero.
\end{theorem}
\begin{proof}
The unobserved rectangle has rank at most $r$. The first $r$ partial
sum bounds of Lemma \ref{radius} therefore give the truncated upper
bound for every symmetric gauge. On the zero transcript in the
lower bound use only the first $r$ singular vector pairs in the
maximizing contraction. Both signs then respect the rank bound.
\end{proof}

In particular even for rank one a deterministic policy must exhaust
one support to guarantee perfect recovery. For randomized policies
we require measurable choices and a budget on every run. The success
probability is taken separately at each fixed input. The general
query model is studied in \cite{sw}, and relative low rank
approximation in \cite{zhang}. Here we seek the sharp cost for
reconstructing the entire block under the rank promise.

\begin{theorem}\label{threshold}
The least cost permitting recovery with positive probability for
every input is
\[
 T_*=\min\{c_Ln_0,\ c_Rm_0,\ (c_L+c_R)r\}.
\]
At this cost a nonadaptive design recovers every fixed input almost
surely. Below it some rank $r$ input has success probability zero.
\end{theorem}
\begin{proof}
One option is to query a basis of either support. Alternatively
take independent standard Gaussian matrices $U,V$ of sizes
$n\times r,m\times r$ over the underlying field. The generalized
Nystr\"om formula \cite{nak}
\[
 (XV)(U^*XV)^\dagger(U^*X)=X
\]
holds almost surely for fixed $X$. Indeed write $X=FG^*$ with
both factors of full column rank $s\le r$. Then $U^*F$ has full
column rank and $G^*V$ full row rank almost surely. Multiplying
$DD^\dagger D=D$ for $D=(U^*F)(G^*V)$ by the corresponding
one-sided inverses proves the identity.

For the converse work on the supports, where the square roots
are invertible. Choose independent $n_0\times r$ and $m_0\times r$
matrices $L,R$ uniformly in their Frobenius unit balls and put
\[
 X=A^{1/2}LR^*B^{1/2}.
\]
This is feasible and of rank $r$ almost surely. Fix the private
seed and condition on $R$. In the remaining variable $L$, left
queries reveal $a^*L$ with $a=A^{1/2}u$, since $B^{1/2}R$ has full
column rank. Right queries reveal $Lb$ with $b=R^*B^{1/2}v$.

After every finite transcript the conditional law of $L$ has a
density on its affine solution space, almost surely. Indeed, given
the preceding answers the next linear map is fixed. Decompose the
current direction space orthogonally into its kernel and the
orthogonal complement of its kernel for that map. Fubini's theorem
gives conditional densities on the fibers, including the case of
a redundant map. This proves the assertion by induction. Stopping
depends only on known answers and the seed.

If the final counts satisfy $p<n_0$ and $q<r$, the solution space
has positive dimension. It contains a direction $xy^*$ with
nonzero $x,y$ perpendicular to all $a$ and all $b$, respectively.
Since $L\mapsto X$ is injective, the conditional probability of
guessing $X$ is zero on this event. Conditioning on $L$ instead
gives zero probability of success on $p<r$ and $q<m_0$. Below
$T_*$ these two events cover every run. Integrating over the seed
and interchanging the order of integration gives zero success
probability for almost every input under the displayed law.
\end{proof}

\section{Expected error without a rank bound}

The preceding separation is substantial for a small rank bound.
For comparison, consider one identity block with no rank promise.

\begin{theorem}\label{haar}
Let $m\ge n$, $B=I_m$, and allow at most $k\le n$ products of unit
cost. For randomized adaptive strategies,
\[
 \inf_{\mathrm{strategies}}\sup_X
 \mathbb E\|X-\widehat X\|_\Phi
 =\Phi\big((\alpha_{k+i})_{i=1}^n\big).
\]
\end{theorem}
\begin{proof}
Query the leading $k$ left eigenvectors for the upper bound.
For the lower bound let $X=(A^{1/2}W,\ 0)$ with $W$ Haar orthogonal
or unitary of size $n$. Grant the stronger oracle returning $Wz$
or $W^*z$ in any direction. It simulates each original query with
one product.

Fix the seed. Each query learns at most one new orthonormal input
and its image. Indeed subtract the known component, normalize any
remainder, and on an adjoint query interchange input and output.
Conditional on what is known, the remaining isometry between the
orthogonal complements is Haar. This follows inductively from
invariance under rotations fixing a queried direction and its
image, since the next direction is fixed given the past.

If $j\le k$ pairs have been learned, let $P$ project onto the known
output span. Conditional on the answers, negating the unknown
isometry preserves its law. Pairing these two possibilities and
using the triangle inequality bounds the conditional expected
error below by the norm of $(A^{1/2}(I-P)W,\ 0)$. Its $i$th singular
value is at least $\alpha_{j+i}$ by interlacing. Average first over
the observations and then over the private seed.
\end{proof}

\section*{The value of the last product}
Take $A=B=I_n$ and unit costs. For a class $\mathcal C$ of
contractions let $R_k(\mathcal C)$ be the infimum over randomized
adaptive strategies of $\sup_{X\in\mathcal C}\mathbb E
\|X-\widehat X\|_F^2$ after $k$ products. Write $\mathcal P_r$ for
rank $r$ partial isometries and $\mathcal C_r$ for contractions
of rank at most $r$. Theorems~\ref{threshold} and~\ref{haar}
suggest studying how much orientation remains unknown just below
the recovery threshold.

\begin{slateconjecture}
If $r/n\to\rho\in(0,1/2)$, then
\[
             R_{2r-1}(\mathcal P_r)\longrightarrow(1-2\rho)^2.
\]
\end{slateconjecture}

The candidate is the complement of the upper Jacobi edge
$4\rho(1-\rho)$ for overlaps of two independent Haar $r$-planes
(Johnstone, arXiv:0803.3408). Probe a random $r$-plane on the
right. Spend the remaining $r-1$ products on the left singular
directions of the observed restriction, omitting the strongest.
The issue is whether alternating sides while learning the principal
angles can improve on this choice.

\begin{slatequestion}
For $r/n\to\rho$ as above and $k/n\to\tau\in(0,2\rho)$, what
is the limiting value of $n^{-1}R_k(\mathcal C_r)$? In which
part of this region does allowing unequal singular values change
the limit from that for $\mathcal P_r$?
\end{slatequestion}

\begin{slatequestion}
Suppose each unit probe receives an additive error of Euclidean
norm at most $\delta$, chosen after seeing the probe and previous
transcript. For $\mathcal C_r$, how much oversampling beyond $2r$
is necessary and sufficient for worst-case expected squared
Frobenius error $O(n\delta^2)$ uniformly over $n\ge4r$ and
$0<\delta\le\sqrt{r/n}$? Can adaptive changes of side achieve
this with $o(r)$ extra products?
\end{slatequestion}

\end{document}